\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[type1]{newpxtext}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{newpxmath}
\usepackage[letterpaper,textwidth=6in,textheight=9in,centering]{geometry}
\usepackage{xcolor,microtype,caption,booktabs,enumitem,tikz}
\usepackage[hidelinks,bookmarksnumbered,hyperfootnotes=false]{hyperref}\usepackage{xurl,needspace}
\definecolor{pfcaption}{gray}{0.28}
\makeatletter
\renewenvironment{thebibliography}[1]{\section*{References}\addcontentsline{toc}{section}{References}\small\urlstyle{same}
  \list{\@biblabel{\@arabic\c@enumiv}}{\settowidth\labelwidth{\@biblabel{#1}}\leftmargin\labelwidth
  \advance\leftmargin\labelsep\setlength\itemsep{4.8pt}\setlength\parsep{0pt}\usecounter{enumiv}
  \let\p@enumiv\@empty\renewcommand\theenumiv{\@arabic\c@enumiv}}\sloppy}{\endlist}
\makeatother

\input{pf-figstyle}
\newcommand{\turnpic}{\raisebox{-0.15em}{\tikz[line cap=round,line width=0.7pt]{\draw (0,0)--(0,0.16);\draw[-{Latex[length=3.4pt,width=3.2pt]}] (0,0.16)--(-0.18,0.35);\draw[-{Latex[length=3.4pt,width=3.2pt]}] (0,0.16)--(0.18,0.35);\fill (0,0.16) circle[radius=0.9pt];}}}
\hypersetup{pdftitle={A walk along a Gallo-Roman dodecahedron},pdfauthor={Robert R. MacGregor}}
\begin{document}
\AddToHook{para/begin}[roman-fit]{\ifnum\inputlineno=219\relax\looseness=-1\relax\fi}
\begingroup\vspace*{-2.6em}
\noindent{\footnotesize\color{pfcaption}\textsc{orcid}\ \href{https://orcid.org/0009-0003-1734-8054}{0009-0003-1734-8054}\hfill v7\enspace$\cdot$\enspace 26 December 2026}\par
\vspace{1.15em}
\begin{center}
  {\LARGE A walk along a Gallo-Roman dodecahedron\par}\vspace{0.8em}
  {\large Robert R. MacGregor\par}
  \vspace{.55em}
  \scalebox{0.80}{\includegraphics[width=0.46\textwidth]{figures/fig-device-A.pdf}%
}
\end{center}
\vspace{.05em}\setlength{\parskip}{2pt}
\begingroup\renewcommand{\thefootnote}{}\renewcommand{\footnoterule}{}%
\footnotetext{\hspace{-1.8em}\textsc{AI statement.} The text, figures and mathematics were generated with
Claude (Fable~5.2, Opus~5.5, Sonnet~5.5) and GPT (Astra~6.3, Sol~6.2)
under the author's direction.\\\textsc{License.} \href{https://creativecommons.org/licenses/by/4.0/}{CC~BY~4.0}.}%
\endgroup
\noindent More than a hundred small hollow bronze dodecahedra are known from across the northwest territories of the
Roman Empire, including France (Roman Gaul) and the United Kingdom (Roman Britannia), although none has been
found in Italy. They date from about AD~200 to the late fourth century~\cite[pp.~31--32]{survey2025} and measure four to ten centimeters across. The twelve faces have openings, usually round and of differing sizes on one object, and each corner
carries a small knob. As Guggenberger's survey points out~\cite{guggenberger2000}, no ancient text or image
describes these objects.

For the Gallo-Roman dodecahedra Guggenberger counts some fifty proposed uses~\cite{guggenberger2000}. Kurzweil~\cite{kurzweil} and
Sparavigna~\cite{sparavigna2,sparavigna} take the objects for rangefinders sighted through opposite holes,
and Wagemans~\cite{wagemans} for a calendar giving the date for sowing. Greiner~\cite{greiner} lists several uses as gauges, and the excavators at Jublains~\cite{guillier} mention a gauge for coin blanks, while Lamb~\cite{lamb} tried a replica as a tool for shaping wax. Guggenberger sees in them a symbol of
the cosmos of Plato's \emph{Timaeus}~\cite{guggenberger2000,guggenberger2013}, a reading he and Leach have
worked out at length~\cite{survey2025}. A Christian work of the early third century, attributed to
Hippolytus, says that the Celts held the druids to be seers who foretold events ``from calculations and numbers by the Pythagorean art''~\cite{hippolytus}. In a draft of 2026 Guggenberger and Leach lead a thread across the
solid in three steps over four knobs, and leave open how the turns would be chosen~\cite{spindle2026}.
Artmann described the objects for mathematicians~\cite{artmann}. Whatever their use, what can one such object teach us?

In 1856 Hamilton described a game with twenty pins in a letter to Graves~\cite[LVII, \S17]{hamiltonpapers}. He presented his icosian game in Dublin in 1857~\cite{hamilton2,applegate}. The player must find a closed walk along the edges of the dodecahedron that visits each corner once. The game grew out of his calculus of roots of unity~\cite{hamilton}. The London toy maker Jaques bought it from him~\cite{graves} and sold a board with pegs and a hand-held dodecahedron with a string to wind from peg to peg~\cite[p.~19]{applegate}, \cite[Week~152, p.~15]{BaezFindsIV}. Guggenberger~\cite[p.~74, n.~54]{guggenberger2000} credits Allason-Jones and Miket with comparing the bronzes to this puzzle, \emph{A Voyage Round the World}. Singmaster~\cite[p.~225]{singmaster} suggested that the Roman objects might be early versions of the game. A note of 2020 proposes winding a string over the knobs through every corner~\cite{tinkerings}.
\par\endgroup
\clearpage

\setlength{\parskip}{2.3pt}

Lucas~\cite[p.~218]{lucas} counts thirty such walks, or Hamiltonian cycles, without distinguishing starting points or directions. Kirkman~\cite{kirkman} and Tait~\cite{tait} studied them on other solids, and
Grinberg~\cite{grinberg} on plane graphs.

Three edges meet at each corner. The walk takes two and leaves one out, so on arriving we can turn only
left or right~\turnpic. This gives a list of twenty turns.
Hamilton wrote out such a list in a memorandum of
7 October 1856 and a letter ten days later~\cite[LVI, (B) and LVII, \S9, (31)]{hamiltonpapers}. We turn right three times, left three times,
then right, left, right, left, and repeat the ten turns. Every walk, begun at a
suitable corner, follows this pattern or the same pattern with left and right exchanged, by a geometric proof of
Hermary that Lucas reports~\cite[pp.~212--215]{lucas}, so that
apart from position the thirty walks are only two, Hamilton's walk and its mirror image, each sitting on the
dodecahedron in fifteen positions, as Khovanov and Robert also count them~\cite[\S3.2]{khovanov}.

Lucas also records that a walk has six faces on the left and six on the right~\cite{lucas}. Each
step separates two faces on opposite sides of the walk. An unused edge lies between faces on the same side.
Give the two sides different colors and the walk follows the edges where the colors meet.
Hamilton's list tells us how to turn once we have chosen the first step.

Could the holes tell us where to start? The dodecahedron we shall walk along is the idealized model in Figure~\ref{fig:net}. We have based the arrangement of the holes on an AI assessment of the photographs we could find online~\cite{joconde,coemgenus,visitor} of the dodecahedron found at Jublains in western France. The excavators' drawing~\cite[Fig.~12]{guillier} follows the method that Duval worked out with Jacques Tits~\cite{duval}, which shows the lower half as seen through the upper. Read in that way it gives the opposite order round~$B$, perhaps because its lower faces were numbered from outside. The bronze has elliptical holes on opposite faces $A$ and $B$ and ten round holes in three sizes~\cite[Fig.~12]{guillier}. In the model, seen from outside, the order clockwise round either ellipse is small, large, medium, large, medium, and the small holes lie on adjoining faces. The holes give us a second way of coloring the faces.

\par\vspace{5pt}
\begingroup\centering\captionsetup{type=figure,margin=0pt,skip=9pt}
  \scalebox{1.1}{\input{figures/fig-net}}\par
  \caption{Our model opened out flat, both halves seen from outside. The small labels show which faces meet when folded back. The darker the face, the larger the round hole. All holes and rings in the model are centered on their faces. We draw two rings round each round hole, at the sizes proposed on page~\pageref{ring-sizes}. The ellipses point to knobs 1 and 16, numbered along the first walk in Figure~\ref{fig:knobs}.}\label{fig:net}
\par\endgroup
\clearpage

On the published measurements of the Jublains bronze dodecahedron~\cite{guillier,sparavigna2}, the three sizes are roughly as $2:3:4$, the numbers whose ratios $2:4$, $2:3$ and $3:4$ the Pythagoreans knew as the octave, the fifth and the fourth, a comparison of the holes with musical intervals that Guggenberger and Leach also make~\cite{spindle2026}.

Going round the model, the ten faces with round holes zigzag between $A$ and $B$, and when they are
numbered $F_1$ to $F_{10}$ in that order, counting round so that $F_{10}$ is followed by $F_1$, each meets the two faces before it and the two
after it, while the even ones also meet $A$ and the odd ones $B$. Opposite faces are five places apart on the zigzag.

Taking the sizes in the model as exactly $2:3:4$, we read from $F_1$ to $F_{10}$
\par\vspace{6pt}{\centering\begingroup
\begin{tikzpicture}[line cap=round,line join=round,x=24pt,y=24pt,
    zz edge/.style={draw=black,line width=0.6pt},
    zz hole/.style={fill=white,draw=black,line width=0.55pt},
    zz lab/.style={font=\scriptsize,inner sep=0pt},
    zz near/.style={font=\fontsize{6.9}{8}\selectfont,text=black!87,inner sep=0pt}]
\foreach \i/\s in {1/2,2/2,3/4,4/3,5/3,6/4,7/4,8/3,9/3,10/4}{
  \pgfmathtruncatemacro{\odd}{mod(\i,2)}
  \pgfmathsetmacro{\sg}{1-2*\odd}
  \pgfmathtruncatemacro{\tint}{\s==2 ? 4 : (\s==3 ? 11 : 20)}
  \path[fill=black!\tint,zz edge] (\i-1,1.5*\sg)--(\i+1,1.5*\sg)--(\i+1,.5*\sg)--(\i,-.5*\sg)--(\i-1,.5*\sg)--cycle;
  \path[zz hole] (\i,.62*\sg) circle[radius=.148*\s];
  \node[zz lab] at (\i,.62*\sg) {$F_{\i}$};
  \node[font=\normalsize,inner sep=0pt,anchor=base] at (\i,-2.72) {$\s$\rlap{\ifnum\i<10 ,\else .\fi}};
}
\node[font=\small,inner sep=0pt,anchor=base] at (6,1.68) {$A$};
\node[font=\small,inner sep=0pt,anchor=base] at (5,-1.97) {$B$};
\node[zz near] at (0.42,0.42) {$F_{10}$};
\node[zz near] at (10.6,-0.4) {$F_{1}$};
\end{tikzpicture}
\endgroup\par}\vspace{4pt}

Of the four kinds of hole only the ellipse can point. In the model we set the long axes parallel, each along a line from the midpoint of an edge to the opposite knob. This is the knob the ellipse points to. On $A$ we choose the one where $A$, $F_2$ and $F_{10}$ meet, and on $B$ the one where $B$, $F_5$ and $F_7$ meet (Figure~\ref{fig:net}).

Seen from straight above $A$ (Figure~\ref{fig:views}, middle), the long axis carried on past the knob runs along the edge leading away from the face, since both lie in the same plane of symmetry of the dodecahedron.

Could the holes, then, take the place of Hamilton's remembered turns? And whichever of $A$ and $B$ comes up, could we begin at the knob the ellipse points to?

\par\vspace{20pt}
\begingroup\centering\captionsetup{type=figure,margin=0pt,skip=9pt}
  \scalebox{1.08}{\input{figures/fig-views}}\par
  \caption{Three views from far away. The shading here shows how the light falls. From left to right we look through the midpoint of $A|F_6$, the edge shared by $A$ and $F_6$, through the center of $A$ and through knob~1, the top corner of $A$ in all three views. In the middle view the long axis points along the edge beyond knob~1. We have chosen the proportions of the ellipse to make it look round in the first view.}\label{fig:views}
\par\endgroup
\clearpage

\setlength{\parskip}{0.5pt}

\par
\begingroup\centering\captionsetup{type=figure,margin=0pt,skip=6pt}
  \scalebox{1.025}{\input{figures/fig-knobs}}\par
  \caption{The twenty knobs and thirty edges laid out flat, with $A$ in the middle and $B$ outside. The darker the face, the larger the round hole. The heavy lines give the two walks. The knobs are numbered along the first and keep their numbers in the second. Heavy circles mark the two the ellipses point to.}\label{fig:knobs}
\par\endgroup
\par\vspace{11pt}

Let us walk on the outside and keep the smaller hole on the left between unequal round holes. At knob~12 in Figure~\ref{fig:knobs} the faces $F_1$, $F_2$ and $F_3$ meet. Two holes are small and the third, on $F_3$, is large. On which side of the walk must $F_3$ lie?

We take two edges there, so at least one runs between a large hole and a small one. Either way $F_3$ lies on the right. At any knob with three round holes this puts a hole smaller than both others on the left and one larger than both on the right. At~3 and~13 this puts $F_1$ and $F_2$ on the left, $F_{10}$ and $F_3$ on the right. At~17 and~7 a medium hole meets two large ones. At~18 and~8 a large hole meets two medium ones. So we find
\[
  F_1,\;F_2,\;F_5,\;F_8 \quad\text{on the left and}\quad
  F_3,\;F_6,\;F_7,\;F_{10} \quad\text{on the right.}
\]
That leaves four faces. At the ends of $A|F_4$ we meet $F_2$, already on the left, and $F_6$, already on the right. If $A$ and $F_4$ were on the same side, all three faces at one end would be on that side and the walk would miss that knob, for no edge there would separate left from right. So $A$ and $F_4$ take opposite sides, and in the same way so do $B$ and $F_9$.

Can $A$ and $B$ take opposite sides too? If $A$ alone of the two were on the left, $F_4$ would join $B$, $F_3$, $F_6$ and $F_7$ on the right. These are all five neighbors of $F_5$, so the walk would close round it in five steps. With $B$ alone on the left the walk would close round $F_8$. The ellipses must stay together.

Either choice works. With the ellipses on the right the six faces on the left lie in a row, and with the ellipses on the left they lie in another,
\[
  F_5,\;F_4,\;F_2,\;F_1,\;F_9,\;F_8
  \qquad\text{or}\qquad
  F_5,\;B,\;F_1,\;F_2,\;A,\;F_8.
\]

In his letter to Graves, Hamilton~\cite[LVII, \S15]{hamiltonpapers} took the boundary of just such a row for his walk. Let us begin at one end of either row. Each new pentagon shares just one edge with those already laid down. Its other four edges take the place of that one on the boundary. The new pentagon can meet none of the others at a corner alone, for any two faces meeting at a corner share an edge.
\clearpage

\setlength{\parskip}{2.1pt}

{\centering
\begin{tikzpicture}[line cap=round,line join=round,x=14pt,y=14pt,
    rw lab/.style={font=\fontsize{9.6}{11}\selectfont,inner sep=0pt}]
\begin{scope}[xshift=0pt] 
\fill[black!12] (-3.181,-0.902)--(-2.622,0.132)--(-3.432,0.983)--(-4.492,0.476)--(-4.338,-0.689)--cycle;
\fill[black!12] (-2.622,0.132)--(-3.181,-0.902)--(-2.371,-1.754)--(-1.311,-1.247)--(-1.466,-0.081)--cycle;
\fill[black!4] (-1.466,-0.081)--(-1.311,-1.247)--(-0.155,-1.460)--(0.405,-0.426)--(-0.405,0.426)--cycle;
\fill[black!4] (-0.405,0.426)--(0.405,-0.426)--(1.466,0.081)--(1.311,1.247)--(0.155,1.460)--cycle;
\fill[black!12] (1.311,1.247)--(1.466,0.081)--(2.622,-0.132)--(3.181,0.902)--(2.371,1.754)--cycle;
\fill[black!12] (3.181,0.902)--(2.622,-0.132)--(3.432,-0.983)--(4.492,-0.476)--(4.338,0.689)--cycle;
\draw[black!60,line width=.46pt] (-3.181,-0.902)--(-2.622,0.132);
\draw[black!60,line width=.46pt] (-1.466,-0.081)--(-1.311,-1.247);
\draw[black!60,line width=.46pt] (-0.405,0.426)--(0.405,-0.426);
\draw[black!60,line width=.46pt] (1.311,1.247)--(1.466,0.081);
\draw[black!60,line width=.46pt] (2.622,-0.132)--(3.181,0.902);
\draw[line width=1.4pt] (-4.492,0.476)--(-4.338,-0.689)--(-3.181,-0.902)--(-2.371,-1.754)--(-1.311,-1.247)--(-0.155,-1.460)--(0.405,-0.426)--(1.466,0.081)--(2.622,-0.132)--(3.432,-0.983)--(4.492,-0.476)--(4.338,0.689)--(3.181,0.902)--(2.371,1.754)--(1.311,1.247)--(0.155,1.460)--(-0.405,0.426)--(-1.466,-0.081)--(-2.622,0.132)--(-3.432,0.983)--cycle;
\node[rw lab] at (-3.613,0.000) {$F_{5}$};
\node[rw lab] at (-2.190,-0.770) {$F_{4}$};
\node[rw lab] at (-0.586,-0.558) {$F_{2}$};
\node[rw lab] at (0.586,0.558) {$F_{1}$};
\node[rw lab] at (2.190,0.770) {$F_{9}$};
\node[rw lab] at (3.613,0.000) {$F_{8}$};
\end{scope}
\node[font=\normalsize,inner sep=0pt,anchor=base] at (102.5pt,-3pt) {or};
\begin{scope}[xshift=205pt] 
\fill[black!12] (-2.622,-0.132)--(-3.181,0.902)--(-4.338,0.689)--(-4.492,-0.476)--(-3.432,-0.983)--cycle;
\fill[white] (-3.181,0.902)--(-2.622,-0.132)--(-1.466,0.081)--(-1.311,1.247)--(-2.371,1.754)--cycle;
\fill[black!4] (-1.311,1.247)--(-1.466,0.081)--(-0.405,-0.426)--(0.405,0.426)--(-0.155,1.460)--cycle;
\fill[black!4] (0.405,0.426)--(-0.405,-0.426)--(0.155,-1.460)--(1.311,-1.247)--(1.466,-0.081)--cycle;
\fill[white] (1.466,-0.081)--(1.311,-1.247)--(2.371,-1.754)--(3.181,-0.902)--(2.622,0.132)--cycle;
\fill[black!12] (2.622,0.132)--(3.181,-0.902)--(4.338,-0.689)--(4.492,0.476)--(3.432,0.983)--cycle;
\draw[black!60,line width=.46pt] (-3.181,0.902)--(-2.622,-0.132);
\draw[black!60,line width=.46pt] (-1.466,0.081)--(-1.311,1.247);
\draw[black!60,line width=.46pt] (-0.405,-0.426)--(0.405,0.426);
\draw[black!60,line width=.46pt] (1.311,-1.247)--(1.466,-0.081);
\draw[black!60,line width=.46pt] (2.622,0.132)--(3.181,-0.902);
\draw[line width=1.4pt] (-4.492,-0.476)--(-3.432,-0.983)--(-2.622,-0.132)--(-1.466,0.081)--(-0.405,-0.426)--(0.155,-1.460)--(1.311,-1.247)--(2.371,-1.754)--(3.181,-0.902)--(4.338,-0.689)--(4.492,0.476)--(3.432,0.983)--(2.622,0.132)--(1.466,-0.081)--(0.405,0.426)--(-0.155,1.460)--(-1.311,1.247)--(-2.371,1.754)--(-3.181,0.902)--(-4.338,0.689)--cycle;
\node[rw lab] at (-3.613,0.000) {$F_{5}$};
\node[rw lab] at (-2.190,0.770) {$B$};
\node[rw lab] at (-0.586,0.558) {$F_{1}$};
\node[rw lab] at (0.586,-0.558) {$F_{2}$};
\node[rw lab] at (2.190,-0.770) {$A$};
\node[rw lab] at (3.613,0.000) {$F_{8}$};
\end{scope}
\end{tikzpicture}%
\par}\vspace{3pt}

The four edges visit three new knobs, keeping a single boundary that never meets itself. By Hermary's count~\cite[pp.~213--214]{lucas} we have five knobs and five lots of three, all twenty. Go counterclockwise round either strip above, keeping it on the left. In both drawings in Figure~\ref{fig:knobs} the small holes are all on the left and the large ones all on the right. Whenever we pass between unequal round holes, one is small or the other large, so the smaller is on the left. On this model the rule singles out two walks from thirty, one~of~each~hand.

Can we walk by the holes alone? At a knob the face ahead lies between the two ways on. Turn left and it lies on our right. Turn right and it lies on our left.

For the first walk all the small and medium holes are on the left, all the large ones and the ellipses on the right. So we turn right for a small or medium hole, left for a large one or an ellipse. The hole ahead is enough.

For the second walk the ellipses change sides and so do two of the medium holes. We can tell which two by what we see through them. Of the four medium holes only those on $F_4$ and $F_9$ face one another. We turn left for a large hole or for a medium one with another medium hole behind it, and right for the rest.

\par\bigskip{\centering \scalebox{1.06}{\begingroup
\begin{tikzpicture}[pf,x=1pt,y=1pt,
    fk/.style={circle,draw,fill=white,line width=.55pt,font=\scriptsize,minimum size=12pt,inner sep=0pt},
    ft/.style={-{Latex[length=6pt,width=5.75pt]},line width=.95pt}]
\foreach \dx/\exitnode in {0/r,194/l}{
\begin{scope}[xshift=\dx pt]
\coordinate (a) at (0,-39);
\coordinate (j) at (0,0);
\coordinate (l) at (150:43);
\coordinate (r) at (30:43);
\draw[black!57,line width=.48pt] (l)--(j)--(r);
\draw[line width=1.75pt] (a)--(j)--(\exitnode);
\draw[ft] ($(a)!.37!(j)$)--($(a)!.59!(j)$);
\draw[ft] ($(j)!.37!(\exitnode)$)--($(j)!.58!(\exitnode)$);
\foreach \k/\id in {a/2,j/3,l/10,r/4}{\node[fk] at (\k) {\id};}
\foreach \ang/\idx/\rr/\al in {210/1/7/left,-30/10/14/right,90/9/10.5/above}{
  \draw[black!83,fill=black!5,line width=.55pt] (\ang:31) circle[radius=\rr pt];
  \node[font=\footnotesize,\al,inner sep=3.6pt] at (\ang:{31+\rr}) {$F_{\idx}$};}
\end{scope}}
\end{tikzpicture}
\endgroup}\par}\bigskip

Let us set out from knob~1 along $F_2|F_{10}$. At knob~2 the small hole of $F_1$ is ahead and both walks turn right. At knob~3 it is the medium hole of $F_9$, with another medium hole behind it. Here the walks part. The first turns right to knob~4, the second left to knob~10.

Only the second walk passes between equal holes, at $F_5|F_4$ and $F_8|F_9$.

To go the other way round, we exchange left and right in either rule. Even if we start on the wrong edge, at most two turns put us right. On an edge the walk leaves out, the two faces lie on the same side of the walk, so the face ahead lies on the other. One turn puts us on the walk going forwards. On a step taken backwards we would need the reverse rule to stay on the walk. So the first turn takes us off and the second brings us back going forwards.

How can we start without telling the ellipses apart? At knobs 1 and 6 on $A$ and 11 and 16 on $B$, the edge leading away from the face starts both walks. Our ellipses point to 1 and 16. Seen from straight above either face, the long axis points along the first step. On $A$ it leads from 1 to 2, with a small hole on the left and a large one on the right. On $B$ it leads from 16 to 17, with a medium hole on the left and a large one on the right.

Are 1 and 16 halfway round the walk from one another? No. From 1 to 16 the first walk takes fifteen steps. The second takes five, by way of 2, 3, 10 and 9. It returns by 17, 18, 14, 15, 11, 12, 13, 20, 19, 6, 7, 8, 4 and 5.
\clearpage

\setlength{\parskip}{0.7pt}

Now two walkers set out together, one from 1 on the first walk and the other from 16 on the second. The first turns three times to the right, three to the left, then right, left, right, left, and the same ten again. These are Hamilton's turns. At each turn the second goes the other way. From 1 through 2 and 3 to~4 the first keeps $F_{10}$ on the right, while from 16 through 17 and 18 to~14 the second keeps $F_5$ on the left.

Opposite the two small and four medium holes on the left of the first walk lie the four large holes and the two medium ones that face one another. These are the six on the right of the second. So the edge opposite each step of the first walk is a step of the second. From any two opposite knobs the walkers stay opposite at every step, one on each walk. Seen from outside the solid, a right turn at one knob is a left turn at the other.

So one walk is the mirror image of the other. Is the arrangement of holes then its own mirror image? In Figure~\ref{fig:net} we see both $A$ and $B$ from outside. Going clockwise round either ellipse, we pass from the small hole to a large one. In a mirror we would come to a medium one. The coloring by size differs from its mirror image as a left glove differs from a right, so that it has a handedness (chirality).

We can see the handedness inside the dodecahedron too. Let us join the center of either small hole to the center of the large hole one step away along the zigzag. For the third corner we take the center of the one medium hole whose face adjoins that of the \emph{other} small hole. From small to medium to large, the two triangles run through $F_1,F_4,F_{10}$ and $F_2,F_9,F_3$. The five faces adjoining $F_2$ have their centers at the corners of a regular pentagon. The first triangle takes one side and two diagonals of this pentagon. The second does the same round $F_1$. They pass through each other like two links of a chain (Figure~\ref{fig:links}).

Seen from above $A$ (Figure~\ref{fig:links}, right), the centers of its five even-numbered neighbors are nearer than the other five. The side from $F_2$ to $F_9$ goes over one side of the other triangle and under the next, so it passes through the triangle between the two crossings. The side from $F_9$ to $F_3$ passes under both, and the third side misses the triangle altogether. On both triangles the arrows lead us from small to medium to large and back. A reflection reverses the way the triangles wind round one another. Can we exchange the two by a rotation?

Let us leave only the two small holes open. A half-turn, a rotation through half a circle about the line through the center of the solid and the midpoint of the edge shared by their faces, exchanges them. At the other end of the line is the only edge between two large holes, $F_6|F_7$. The same half-turn exchanges the other two large holes and takes the two neighboring medium holes $F_4,F_5$ to $F_9,F_8$. So it exchanges the triangles, taking small to small, medium to medium and large to large.

\par\vspace{12pt}
\begingroup\centering\captionsetup{type=figure,margin=0pt,skip=6pt}
  \scalebox{1.08}{\input{figures/fig-links}}\par
  \caption{The model as if made of glass, and the same triangles seen from far above $A$. The two short heavy lines on the left are the edge between the small holes and the segment common to the two filled triangles. At each crossing on the right the unbroken line passes in front.}\label{fig:links}
\par\endgroup
\clearpage

\setlength{\parskip}{0pt}

\par
\begingroup\centering\captionsetup{type=figure,margin=0pt,skip=5pt}
  \scalebox{0.945}{\begin{tikzpicture}[line cap=round,line join=round]
\tikzset{
  ht face/.style={fill=black!9,draw=black,line width=0.45pt},
  ht hole/.style={fill=white,draw=black,line width=0.55pt},
  ht quiet/.style={fill=white,draw=black!70,line width=0.4pt},
  ht strong/.style={fill=white,draw=black,line width=0.95pt},
  ht line/.style={draw=black,line width=0.75pt},
  ht dashline/.style={draw=black,line width=0.75pt,dash pattern=on 3pt off 2pt},
  ht turn/.style={draw=black,line width=0.6pt,-{Latex[length=3.6pt,width=3.2pt]}},
  ht mark/.style={draw=black,line width=1.9pt,line cap=round},
  ht lab/.style={font=\scriptsize,inner sep=0.8pt},
  ht word/.style={font=\footnotesize,inner sep=1pt},
}
\begin{scope}[xshift=0.00cm]
\path[ht face] (-0.230,0.708)--(-0.602,0.437)--(-0.744,0.000)--(-0.602,-0.437)--(-0.230,-0.708)--(0.230,-0.708)--(0.602,-0.437)--(0.744,-0.000)--(0.602,0.437)--(0.230,0.708)--cycle;
\path[ht face] (0.230,0.708)--(0.372,1.145)--(0.000,1.416)--(-0.372,1.145)--(-0.230,0.708)--cycle;
\path[ht face] (-0.230,0.708)--(-0.372,1.145)--(-0.832,1.145)--(-0.974,0.708)--(-0.602,0.437)--cycle;
\path[ht face] (-0.602,0.437)--(-0.974,0.708)--(-1.346,0.437)--(-1.204,0.000)--(-0.744,0.000)--cycle;
\path[ht face] (-0.744,0.000)--(-1.204,0.000)--(-1.346,-0.437)--(-0.974,-0.708)--(-0.602,-0.437)--cycle;
\path[ht face] (-0.602,-0.437)--(-0.974,-0.708)--(-0.832,-1.145)--(-0.372,-1.145)--(-0.230,-0.708)--cycle;
\path[ht face] (-0.230,-0.708)--(-0.372,-1.145)--(-0.000,-1.416)--(0.372,-1.145)--(0.230,-0.708)--cycle;
\path[ht face] (0.230,-0.708)--(0.372,-1.145)--(0.832,-1.145)--(0.974,-0.708)--(0.602,-0.437)--cycle;
\path[ht face] (0.602,-0.437)--(0.974,-0.708)--(1.346,-0.437)--(1.204,-0.000)--(0.744,-0.000)--cycle;
\path[ht face] (0.744,0.000)--(1.204,0.000)--(1.346,0.437)--(0.974,0.708)--(0.602,0.437)--cycle;
\path[ht face] (0.602,0.437)--(0.974,0.708)--(0.832,1.145)--(0.372,1.145)--(0.230,0.708)--cycle;
\path[ht hole] (90:1.024) circle[radius=0.1069];
\node[ht lab] at (0.000,1.645) {$F_{1}$};
\path[ht hole] (126:1.024) circle[radius=0.1069];
\node[ht lab] at (-0.967,1.331) {$F_{2}$};
\draw[black!74,line width=.58pt,dash pattern=on 2.5pt off 1.6pt] (108:1.74)--(288:1.74);
\begin{scope}[shift={(108:1.55)},rotate=108]\draw[ht turn] (-40:0.065 and 0.17) arc[start angle=-40,end angle=-320,x radius=0.065,y radius=0.17];\end{scope}
\node[ht word,anchor=base] at (0,-2.035) {small};
\end{scope}
\begin{scope}[xshift=3.56cm]
\path[ht face] (-0.230,0.708)--(-0.602,0.437)--(-0.744,0.000)--(-0.602,-0.437)--(-0.230,-0.708)--(0.230,-0.708)--(0.602,-0.437)--(0.744,-0.000)--(0.602,0.437)--(0.230,0.708)--cycle;
\path[ht face] (0.230,0.708)--(0.372,1.145)--(0.000,1.416)--(-0.372,1.145)--(-0.230,0.708)--cycle;
\path[ht face] (-0.230,0.708)--(-0.372,1.145)--(-0.832,1.145)--(-0.974,0.708)--(-0.602,0.437)--cycle;
\path[ht face] (-0.602,0.437)--(-0.974,0.708)--(-1.346,0.437)--(-1.204,0.000)--(-0.744,0.000)--cycle;
\path[ht face] (-0.744,0.000)--(-1.204,0.000)--(-1.346,-0.437)--(-0.974,-0.708)--(-0.602,-0.437)--cycle;
\path[ht face] (-0.602,-0.437)--(-0.974,-0.708)--(-0.832,-1.145)--(-0.372,-1.145)--(-0.230,-0.708)--cycle;
\path[ht face] (-0.230,-0.708)--(-0.372,-1.145)--(-0.000,-1.416)--(0.372,-1.145)--(0.230,-0.708)--cycle;
\path[ht face] (0.230,-0.708)--(0.372,-1.145)--(0.832,-1.145)--(0.974,-0.708)--(0.602,-0.437)--cycle;
\path[ht face] (0.602,-0.437)--(0.974,-0.708)--(1.346,-0.437)--(1.204,-0.000)--(0.744,-0.000)--cycle;
\path[ht face] (0.744,0.000)--(1.204,0.000)--(1.346,0.437)--(0.974,0.708)--(0.602,0.437)--cycle;
\path[ht face] (0.602,0.437)--(0.974,0.708)--(0.832,1.145)--(0.372,1.145)--(0.230,0.708)--cycle;
\path[ht hole] (198:1.024) circle[radius=0.1603];
\path[ht hole] (234:1.024) circle[radius=0.1603];
\path[ht hole] (342:1.024) circle[radius=0.1603];
\path[ht hole] (378:1.024) circle[radius=0.1603];
\draw[black!74,line width=.58pt,dash pattern=on 2.5pt off 1.6pt] (108:1.74)--(288:1.74);
\begin{scope}[shift={(108:1.55)},rotate=108]\draw[ht turn] (-40:0.065 and 0.17) arc[start angle=-40,end angle=-320,x radius=0.065,y radius=0.17];\end{scope}
\node[ht word,anchor=base] at (0,-2.035) {medium};
\end{scope}
\begin{scope}[xshift=7.12cm]
\path[ht face] (-0.230,0.708)--(-0.602,0.437)--(-0.744,0.000)--(-0.602,-0.437)--(-0.230,-0.708)--(0.230,-0.708)--(0.602,-0.437)--(0.744,-0.000)--(0.602,0.437)--(0.230,0.708)--cycle;
\path[ht face] (0.230,0.708)--(0.372,1.145)--(0.000,1.416)--(-0.372,1.145)--(-0.230,0.708)--cycle;
\path[ht face] (-0.230,0.708)--(-0.372,1.145)--(-0.832,1.145)--(-0.974,0.708)--(-0.602,0.437)--cycle;
\path[ht face] (-0.602,0.437)--(-0.974,0.708)--(-1.346,0.437)--(-1.204,0.000)--(-0.744,0.000)--cycle;
\path[ht face] (-0.744,0.000)--(-1.204,0.000)--(-1.346,-0.437)--(-0.974,-0.708)--(-0.602,-0.437)--cycle;
\path[ht face] (-0.602,-0.437)--(-0.974,-0.708)--(-0.832,-1.145)--(-0.372,-1.145)--(-0.230,-0.708)--cycle;
\path[ht face] (-0.230,-0.708)--(-0.372,-1.145)--(-0.000,-1.416)--(0.372,-1.145)--(0.230,-0.708)--cycle;
\path[ht face] (0.230,-0.708)--(0.372,-1.145)--(0.832,-1.145)--(0.974,-0.708)--(0.602,-0.437)--cycle;
\path[ht face] (0.602,-0.437)--(0.974,-0.708)--(1.346,-0.437)--(1.204,-0.000)--(0.744,-0.000)--cycle;
\path[ht face] (0.744,0.000)--(1.204,0.000)--(1.346,0.437)--(0.974,0.708)--(0.602,0.437)--cycle;
\path[ht face] (0.602,0.437)--(0.974,0.708)--(0.832,1.145)--(0.372,1.145)--(0.230,0.708)--cycle;
\path[ht hole] (162:1.024) circle[radius=0.2138];
\path[ht hole] (270:1.024) circle[radius=0.2138];
\path[ht hole] (306:1.024) circle[radius=0.2138];
\path[ht hole] (414:1.024) circle[radius=0.2138];
\draw[black!74,line width=.58pt,dash pattern=on 2.5pt off 1.6pt] (108:1.74)--(288:1.74);
\begin{scope}[shift={(108:1.55)},rotate=108]\draw[ht turn] (-40:0.065 and 0.17) arc[start angle=-40,end angle=-320,x radius=0.065,y radius=0.17];\end{scope}
\node[ht word,anchor=base] at (0,-2.035) {large};
\end{scope}
\begin{scope}[xshift=10.68cm]
\path[ht face] (-0.230,0.708)--(-0.602,0.437)--(-0.744,0.000)--(-0.602,-0.437)--(-0.230,-0.708)--(0.230,-0.708)--(0.602,-0.437)--(0.744,-0.000)--(0.602,0.437)--(0.230,0.708)--cycle;
\path[ht face] (0.230,0.708)--(0.372,1.145)--(0.000,1.416)--(-0.372,1.145)--(-0.230,0.708)--cycle;
\path[ht face] (-0.230,0.708)--(-0.372,1.145)--(-0.832,1.145)--(-0.974,0.708)--(-0.602,0.437)--cycle;
\path[ht face] (-0.602,0.437)--(-0.974,0.708)--(-1.346,0.437)--(-1.204,0.000)--(-0.744,0.000)--cycle;
\path[ht face] (-0.744,0.000)--(-1.204,0.000)--(-1.346,-0.437)--(-0.974,-0.708)--(-0.602,-0.437)--cycle;
\path[ht face] (-0.602,-0.437)--(-0.974,-0.708)--(-0.832,-1.145)--(-0.372,-1.145)--(-0.230,-0.708)--cycle;
\path[ht face] (-0.230,-0.708)--(-0.372,-1.145)--(-0.000,-1.416)--(0.372,-1.145)--(0.230,-0.708)--cycle;
\path[ht face] (0.230,-0.708)--(0.372,-1.145)--(0.832,-1.145)--(0.974,-0.708)--(0.602,-0.437)--cycle;
\path[ht face] (0.602,-0.437)--(0.974,-0.708)--(1.346,-0.437)--(1.204,-0.000)--(0.744,-0.000)--cycle;
\path[ht face] (0.744,0.000)--(1.204,0.000)--(1.346,0.437)--(0.974,0.708)--(0.602,0.437)--cycle;
\path[ht face] (0.602,0.437)--(0.974,0.708)--(0.832,1.145)--(0.372,1.145)--(0.230,0.708)--cycle;
\path[ht hole] (0,0) ellipse[x radius=.214,y radius=.252];
\draw[black!74,line width=.58pt,dash pattern=on 2.5pt off 1.6pt] (180:1.74)--(360:1.74);
\begin{scope}[shift={(180:1.55)},rotate=180]\draw[ht turn] (-40:0.065 and 0.17) arc[start angle=-40,end angle=-320,x radius=0.065,y radius=0.17];\end{scope}
\node[ht word,anchor=base] at (0,-2.035) {ellipses};
\end{scope}
\end{tikzpicture}}\par
  \caption{The ten faces of the zigzag drawn in a ring round $A$, with $B$ beneath it. A half-turn appears here as a flip across the dashed line. Each puts open holes on open holes. The axis is the same for all three sizes of round hole and different for the ellipses.}\label{fig:kinds}
\par\endgroup
\par\vspace{9pt}

As Tapp describes~\cite{tapp}, the regular dodecahedron has 120 symmetries. Sixty are rotations and the other sixty reverse handedness. Any rotation taking every round hole to one of its own size must keep the edge between the small holes (Figure~\ref{fig:kinds}, left). It can leave both ends fixed, which leaves the whole solid still, or exchange them, which gives the half-turn we have just made.

The half-turn exchanges $A$ and $B$, but it cannot exchange the knobs the ellipses point to, for knob~1 lies on $F_2$ and knob~16 on neither face with a small hole (Figure~\ref{fig:knobs}). It takes knob~1 to knob~11 and knob~16 to knob~6. Thus no rotation but the identity preserves the whole arrangement. To exchange the ellipses, long axis for long axis, we must take knob~1 to knob~16 as well as $A$ to $B$. This other half-turn reverses the line joining the knobs and the line joining the face centers, so its axis is perpendicular to both and parallel to the short axes (Figure~\ref{fig:kinds}).

In either walk the half-turn of the round holes keeps the six faces on each side together. So it takes the walk to itself in the same direction. One half-turn fixes no knob and two bring us back, so it carries us ten steps on. The second half of Hamilton's list repeats the first.

A half-turn that carries the walker ten steps on cannot turn a step end for end. So both walks miss $F_1|F_2$ and $F_6|F_7$, the two edges it reverses. Only these edges are thin in both drawings of Figure~\ref{fig:knobs}.

Let us imagine picking up the model. What would we see? Through a smaller hole and the larger one opposite it the rims line up at one distance only, as Sparavigna describes~\cite[Appendix~A]{sparavigna}. Lalanne~\cite{lalanne} computed such distances from the published~drawing.

Put the eye on the line through the two centers and let light in only through the far hole (Figure~\ref{fig:sight}). Count the width between opposite faces as~1 and measure from the eye to the near face. To line up the rims, a hole twice as wide must be twice as far away. So with a small hole in front of a large one the near face is at~1 and the far face at~2. With a medium hole in front the far face must be a third farther away, which puts the near one at~3 and the far one at~4.

\par\vspace{9pt}
\begingroup\centering\captionsetup{type=figure,margin=0pt,skip=5pt}
  \scalebox{0.947}{\begingroup
\begin{tikzpicture}[x=1pt,y=1pt,pf]
\newcommand{\eyeat}[1]{\begin{scope}[xshift=#1pt]
  \draw[black,line width=.93pt] (0,6.15)--(11.45,.7) .. controls (12.5,.2) and (12.5,-.2) .. (11.45,-.7)--(0,-6.15);
  \draw[black,line width=.7pt] (1.4,5.28) .. controls (-.3,2.) and (-.3,-2.) .. (1.4,-5.28);
  \fill (.7,0) ellipse[x radius=1.05pt,y radius=3.2pt];\end{scope}}
\foreach \i/\off/\gap/\labelone/\labeltwo in {1/0/4.6353/{$F_2$}/{$F_7$},3/157/6.953/{$F_5$}/{$F_{10}$}}{
\begin{scope}[xshift=\off pt]
  \pgfmathsetmacro{\eyex}{40*(\i+1)}
  \fill[black!10] (0,9.2706)--(\eyex,0)--(0,-9.2706)--cycle;
  \draw[black!66,line width=.48pt] (0,9.2706)--(\eyex,0)--(0,-9.2706);
  \ifnum\i=3
    \draw[thin,black!55] (80,4.6353)--(80,-4.6353) (120,2.31765)--(120,-2.31765);
  \fi
  \draw[line width=1pt] (0,9.2706)--(0,12.3607)--(24.7214,24.7214)--(40,15.2786)--(40,\gap)
      (40,-\gap)--(40,-12.3607)--(15.2786,-24.7214)--(0,-15.2786)--(0,-9.2706);
  \node[above,inner sep=3pt] at (0,13) {\labeltwo};
  \node[above,inner sep=3pt] at (40,17) {\labelone};
  \eyeat{\eyex}
  \foreach \p in {0,...,\i} {
    \draw[line width=.48pt] ({40*\p},-34)--({40*(\p+1)},-34) ({40*\p},-31.5)--({40*\p},-36.5);
  }
  \draw[line width=.48pt] (\eyex,-31.5)--(\eyex,-36.5);
  \node[below=3pt,font=\footnotesize] at ({(\eyex+40)/2},-34) {distance \i};
\end{scope}}
\end{tikzpicture}
\endgroup}\par
  \caption{Two views through the model, drawn in section. In the view $F_2$ over $F_7$ the eye is one width from $F_2$, and in the view $F_5$ over $F_{10}$ it is three widths from $F_5$. The lines of sight pass through both rims.}\label{fig:sight}
\par\endgroup
\clearpage

\setlength{\parskip}{1.6pt}

Four views are pinned in this way, each to one distance. Naming the near face first, we have $F_1$ over $F_6$ and $F_2$ over $F_7$ at distance~1, $F_5$ over $F_{10}$ and $F_8$ over $F_3$ at distance~3 (Figure~\ref{fig:chart} in the appendix). Between equal holes the farther one always looks smaller.

With the model's exact sizes $2:3:4$ we can choose the turn at a medium hole on the second walk by sighting through it from distance~3. We turn right if the disk of light fills the hole and left if it falls short of the rim. At knob~3 it falls short.

In Figure~\ref{fig:knobs} we began by comparing neighboring holes. Let us compare opposite holes instead. If we put the four near faces on the left of the walk and the four far faces on the right, we have the same eight faces on the same sides. The ellipses must again stay together, and either choice of side gives a walk. So the four pinned views alone pick out the same two walks. On changing walks just four faces change sides. They make up the two pairs whose rims can never line up at a finite distance, the two equal medium holes and the two ellipses.

The faces with the round holes also have rings around them. What might the rings reveal? The excavators show three engraved circles round each of the ten holes and none round either ellipse~\cite[Fig.~12]{guillier}, without giving their diameters. One runs close to the rim~\cite[\S4, Fig.~2]{sparavigna}. In the model we use the two farther out. To go from a diameter of 3 to one of 4 we can add 1 or increase 3 by a third. One more step in each way gives the arithmetic progression $2,3,4,5$ and the geometric progression $3,4,5\tfrac13$.

So far the holes could all be larger or smaller together, for their rims would still line up at the same distances. But let us suppose these two rings have diameters~5 and~$5\tfrac13$, the larger fully inscribed in its face.\label{ring-sizes} The geometric progression then ends at the inscribed circle, which fixes the size of every hole and ring. The large hole is three quarters as wide as this circle. In sixteenths of its diameter the holes measure 6, 9 and 12, the rings 15 and 16. The inner of these two rings continues the equal steps, the outer the equal ratios. So 12 is the arithmetic mean of 9 and 15 and the geometric mean of 9 and 16.

The two progressions $6,9,12,15$ and $9,12,16$ give us five diameters. We now look through $F_5$ at the large hole in $F_{10}$ (Figure~\ref{fig:f5}). As we draw back, the disk of light fills more of the near hole. At distance~1 it measures 6 across on the near face, the size of a small hole. At distance~3 it fills the medium hole, 9 across.

What do we see halfway between? At distance~2 no pair of rims lines up. The far face is at~3, so the disk measures two thirds of 12. And here we meet eight for the first time as a diameter, supplied by observation alone.

\par\vspace{13pt}
\begingroup\centering\captionsetup{type=figure,margin=0pt,skip=8pt}
  \scalebox{1.09}{\begingroup
\begin{tikzpicture}[line cap=round,line join=round,
    fv face/.style={draw=black,line width=.7pt,fill=black!4},
    fv rim/.style={draw=black,line width=.85pt,fill=black!14},
    fv far/.style={draw=black,line width=.6pt,dash pattern=on 2pt off 1.5pt,fill=white},
    fv ring/.style={draw=black!62,line width=.4pt},
    fv label/.style={font=\footnotesize,inner sep=0pt}]
\pgfmathsetmacro{\fvvertex}{8/cos(36)}
\def\fvnear{9}\def\fvfar{12}
\pgfmathsetmacro{\fvfarhole}{\fvfar/(16*(1+sqrt(5)))}
\pgfmathsetmacro{\fvnearhole}{\fvnear/(16*(1+sqrt(5)))}
\def\fvunit{4.2}\def\fvwidth{18}\def\fvpitch{119}
\def\fvtop{71}\def\fvname{51}\def\fvbase{45}
\input{figures/diameter-ruler}
\newcommand{\fveye}{%
  \draw[black,line width=.8pt] (0,4.3)--(8.3,.55) .. controls (9.1,.15) and (9.1,-.15) .. (8.3,-.55)--(0,-4.3);
  \draw[black,line width=.6pt] (1,3.85) .. controls (-.15,1.5) and (-.15,-1.5) .. (1,-3.85);
  \fill (.66,0) ellipse[x radius=.82pt,y radius=2.3pt];}
\newcommand{\fvsection}[1]{%
  \begin{scope}[x=\fvwidth pt,y=\fvwidth pt,shift={({-(#1+1)/2-.3},0)}]
    \path[fill=black!10,draw=none] (0,\fvfarhole)--({1+#1},0)--(0,-\fvfarhole)--cycle;
    \draw[black!69,line width=.35pt] (0,\fvfarhole)--({1+#1},0)--(0,-\fvfarhole);
    \foreach \j in {1,...,#1}{
      \pgfmathsetmacro{\h}{\fvfarhole*(#1+1-\j)/(#1+1)}
      \draw[black!63,line width=.3pt] (\j,-\h)--(\j,\h);}
    \begin{scope}[draw=black,line width=.8pt,line cap=butt]
      \draw (0,\fvfarhole)--(0,.309017)--(.618034,.618034)--(1,.381966)--(1,\fvnearhole);
      \draw (1,-\fvnearhole)--(1,-.309017)--(.381966,-.618034)--(0,-.381966)--(0,-\fvfarhole);
    \end{scope}
    \begin{scope}[x=1pt,y=1pt,shift={({\fvwidth*(#1+1)+1.5},0)}]\fveye\end{scope}
  \end{scope}}
\foreach \k in {1,2,3}{
  \begin{scope}[xshift={(\k-2)*\fvpitch pt}]
    \pgfmathtruncatemacro{\disk}{\fvfar*\k/(\k+1)}
    \begin{scope}[yshift=\fvtop pt]\fvsection{\k}\end{scope}
    \node[fv label] at (0,\fvname pt) {distance \k};
    \begin{scope}[x=\fvunit pt,y=\fvunit pt]
      \path[fv face] (90:\fvvertex)--(162:\fvvertex)--(234:\fvvertex)
                     --(306:\fvvertex)--(18:\fvvertex)--cycle;
      \foreach \r in {7.5,8} \draw[fv ring] (0,0) circle[radius=\r];
      \ifnum\disk=\fvnear\relax
        \path[fv rim,fill=white] (0,0) circle[radius={\fvnear/2}];
        \diameterruler{\fvnear,15,16}
      \else
        \path[fv rim] (0,0) circle[radius={\fvnear/2}];
        \path[fv far] (0,0) circle[radius={\disk/2}];
        \diameterruler{\disk,\fvnear,15,16}
      \fi
    \end{scope}
    \node[fv label] at (0,-\fvbase pt) {$\disk,\ \fvnear,\ 15,\ 16$};
  \end{scope}}
\end{tikzpicture}
\endgroup}\par
  \caption{Three views through $F_5$. From the center out, the marks give the diameters of the disk of light, the near hole and the two rings in the plane of $F_5$. At distance~3 the first two marks fall together. Distance~1 is about five centimeters~\cite[\S48]{guillier}, perhaps too close to focus on the rings.}\label{fig:f5}
\par\endgroup
\clearpage

Between 6 and 12 the holes carry the arithmetic mean, 9, and leave the harmonic mean, 8, to the eye and to memory. As 9 lies halfway between 6 and 12, so $1/8$ lies halfway between $1/6$ and $1/12$. With 9 the octave divides into a fifth and a fourth, with 8 into a fourth and a~fifth.

We could find the 6 and the 8 without drawing back, by keeping the model at a fixed distance and turning it. If we hold it by knob~14, where $F_3$, $F_4$ and $F_5$ meet, and by knob~4 opposite it, a third of a turn brings the next of the three faces before the eye. Through $F_3$ at distance~2 we see a disk of 6 in a hole of 12, for the hole behind it is 9 across. Behind $F_4$ the hole is again 9 across, so the disk is still 6, now in a hole of 9. We carry the 6 and the 12 in memory, underlined below. Through $F_5$ the near hole stays 9 across, while the one behind it changes from 9 to~12. Here are the two means, a disk of 8 in a hole of 9.

\par\smallskip{\centering \scalebox{1.03}{\begingroup
\input{figures/diameter-ruler}
\begin{tikzpicture}[line cap=round,line join=round,
    face/.style={draw=black,line width=.7pt,fill=black!4},
    rim/.style={draw=black,line width=.85pt,fill=black!14},
    light/.style={draw=black,line width=.6pt,dash pattern=on 2pt off 1.5pt,fill=white},
    ring/.style={draw=black!62,line width=.4pt},
    turn/.style={draw=black,line width=.9pt,-{Latex[length=5pt,width=4pt]}},
    view/.style={font=\footnotesize,inner sep=0pt}]
\def\viewunit{4.2}\def\viewpitch{119}
\pgfmathsetmacro{\vertex}{8/cos(36)}
\foreach \k/\faceid/\farid/\hole/\farhole in {-1/3/8/12/9,0/4/9/9/9,1/5/10/9/12}{
  \pgfmathtruncatemacro{\disk}{2*\farhole/3}
  \begin{scope}[xshift={\k*\viewpitch pt}]
    \begin{scope}[x=\viewunit pt,y=\viewunit pt]
      \path[face] (90:\vertex)--(162:\vertex)--(234:\vertex)
                       --(306:\vertex)--(18:\vertex)--cycle;
      \foreach \r in {7.5,8} \draw[ring] (0,0) circle[radius=\r];
      \path[rim] (0,0) circle[radius={\hole/2}];
      \path[light] (0,0) circle[radius={\disk/2}];
      \diameterruler{\disk,\hole,15,16}
    \end{scope}
    \node[view] at (0,51pt) {$F_{\faceid}$ over $F_{\farid}$};
    \node[view] at (0,-45pt) {\vphantom{6}\smash{%
      \ifnum\k=-1 $\disk,\ \underline{\hole},\ 15,\ 16$%
      \else\ifnum\k=0 $\underline{\disk},\ \hole,\ 15,\ 16$%
      \else $\disk,\ \hole,\ 15,\ 16$\fi\fi}};
  \end{scope}
}
\foreach \s in {-.5,.5}
  \draw[turn] ({\s*\viewpitch pt},-22pt) ++(126:26pt) arc[start angle=126,end angle=54,radius=26pt];
\end{tikzpicture}
\endgroup}\par}\smallskip

A rod twice the width of the model would give distance~2. A longer rod could have marked all three distances. In grave~3040 at Krefeld-Gellep a rod-shaped piece of bone lay beside a dodecahedron~\cite[pp.~69, 75, Fig.~4]{guggenberger2000}, \cite[pp.~19--20]{reichmann}. It was too decayed to lift and its use is unknown.

Let us draw a line touching a large hole. The radius to the point of contact, half the chord cut from the inner ring and the ring's radius form a right triangle. Doubling it gives the $9,12,15$ triangle, three times the $3,4,5$ triangle. The chord is as long as a medium hole is wide. If the line touches a medium hole, we get the width of a large one.

Since the outer ring is inscribed in its face, an edge of 21 millimeters makes the ring 28.9 millimeters across and the holes 10.8, 16.3 and 21.7. The excavators' figures~\cite[Fig.~12]{guillier} range from 10.5 to 11.5, 15.5 to 17 and 21 to 22, within a millimeter in each case.

What proportions make the ellipse look round in the first view of Figure~\ref{fig:views}? The outer rings, touching at the midpoints of the twenty edges between faces with round holes, give us a triangle. Take the two large holes next to $A$, in $F_6$ and $F_{10}$, and the two medium ones next to $B$, in $F_5$ and $F_9$. Their outer rings touch in pairs at $Y$ and $Z$ (Figure~\ref{fig:contacts}).

\par\vspace{8pt}
\begingroup\centering\captionsetup{type=figure,margin=0pt,skip=7pt}
  \scalebox{1.02}{\begin{tikzpicture}[line cap=round,line join=round]
\tikzset{
  ct face/.style={fill=black!4,draw=none},
  ct far/.style={draw=black!30,line width=0.35pt},
  ct near/.style={draw=black!62,line width=0.6pt},
  ct edge/.style={draw=black,line width=1.0pt},
  ct rim/.style={draw=black,line width=0.55pt},
  ct rim far/.style={draw=black!45,line width=0.4pt},
  ct axis/.style={draw=black!62,line width=0.4pt},
  ct tri/.style={fill=black!14,draw=black,line width=0.8pt,line join=round},
  ct pt/.style={circle,fill=black,inner sep=0pt,minimum size=3.2pt},
  ct lab/.style={font=\footnotesize,inner sep=1.5pt},
  ct flab/.style={font=\scriptsize,inner sep=1pt},
}
\path[ct face] (0.945,1.304)--(1.160,1.827)--(-0.228,2.059)--(-1.301,1.679)--(-0.576,1.212)--cycle;
\path[ct face] (-0.932,-0.272)--(-0.576,1.212)--(-1.301,1.679)--(-2.105,0.483)--(-1.877,-0.723)--cycle;
\path[ct face] (0.369,-1.098)--(-0.932,-0.272)--(-1.877,-0.723)--(-1.160,-1.827)--(0.228,-2.059)--cycle;
\path[ct face] (1.529,-0.124)--(0.945,1.304)--(-0.576,1.212)--(-0.932,-0.272)--(0.369,-1.098)--cycle;
\path[ct face] (0.228,-2.059)--(1.301,-1.679)--(2.105,-0.483)--(1.529,-0.124)--(0.369,-1.098)--cycle;
\path[ct face] (2.105,-0.483)--(1.877,0.723)--(1.160,1.827)--(0.945,1.304)--(1.529,-0.124)--cycle;
\path[ct far] (0.932,0.272)--(1.877,0.723);
\path[ct far] (0.932,0.272)--(0.576,-1.212);
\path[ct far] (0.576,-1.212)--(1.301,-1.679);
\path[ct far] (0.932,0.272)--(-0.369,1.098);
\path[ct far] (-0.228,2.059)--(-0.369,1.098);
\path[ct far] (-0.369,1.098)--(-1.529,0.124);
\path[ct far] (-1.529,0.124)--(-0.945,-1.304);
\path[ct far] (0.576,-1.212)--(-0.945,-1.304);
\path[ct far] (-1.529,0.124)--(-2.105,0.483);
\path[ct far] (-0.945,-1.304)--(-1.160,-1.827);
\path[ct rim far] (-1.523,-0.650) ellipse[x radius=1.063,y radius=0.287,rotate=113.09];
\path[ct tri] (-0.939,1.446)--(-1.991,-0.120)--(1.817,-0.303)--cycle;
\path[ct near] (-0.228,2.059)--(1.160,1.827);
\path[ct near] (-0.228,2.059)--(-1.301,1.679);
\path[ct near] (-0.576,1.212)--(0.945,1.304);
\path[ct near] (1.160,1.827)--(0.945,1.304);
\path[ct near] (2.105,-0.483)--(1.301,-1.679);
\path[ct near] (1.877,0.723)--(2.105,-0.483);
\path[ct near] (1.160,1.827)--(1.877,0.723);
\path[ct near] (-1.301,1.679)--(-2.105,0.483);
\path[ct near] (-1.877,-0.723)--(-1.160,-1.827);
\path[ct near] (-1.877,-0.723)--(-0.932,-0.272);
\path[ct near] (-0.576,1.212)--(-0.932,-0.272);
\path[ct near] (-0.932,-0.272)--(0.369,-1.098);
\path[ct near] (0.369,-1.098)--(0.228,-2.059);
\path[ct near] (-1.160,-1.827)--(0.228,-2.059);
\path[ct near] (0.369,-1.098)--(1.529,-0.124);
\path[ct near] (0.945,1.304)--(1.529,-0.124);
\path[ct near] (1.301,-1.679)--(0.228,-2.059);
\path[ct axis] (-0.939,1.446)--(1.160,1.827);
\path[ct rim] (-0.000,1.616) ellipse[x radius=0.909,y radius=0.281,rotate=-177.36];
\path[ct rim] (-1.358,0.476) ellipse[x radius=1.063,y radius=0.582,rotate=70.70];
\path[ct rim] (1.107,-1.088) ellipse[x radius=1.063,y radius=0.458,rotate=45.48];
\path[ct rim] (1.523,0.650) ellipse[x radius=1.063,y radius=0.287,rotate=113.09];
\path[ct edge] (-1.301,1.679)--(-0.576,1.212);
\path[ct edge] (-2.105,0.483)--(-1.877,-0.723);
\path[ct edge] (2.105,-0.483)--(1.529,-0.124);
\path[fill=black!8,draw=black!38,line width=0.35pt] (0.932,0.272) circle[radius=0.070];
\path[fill=black!8,draw=black!38,line width=0.35pt] (0.576,-1.212) circle[radius=0.070];
\path[fill=black!8,draw=black!38,line width=0.35pt] (-0.369,1.098) circle[radius=0.070];
\path[fill=black!8,draw=black!38,line width=0.35pt] (-1.529,0.124) circle[radius=0.070];
\path[fill=black!8,draw=black!38,line width=0.35pt] (-0.945,-1.304) circle[radius=0.070];
\begin{scope}\clip (-0.228,2.059) circle[radius=0.078];\fill[black!24] (-0.228,2.059) circle[radius=0.078];\fill[black!3] (-0.253,2.088) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (-0.228,2.059) circle[radius=0.078];
\begin{scope}\clip (1.160,1.827) circle[radius=0.078];\fill[black!24] (1.160,1.827) circle[radius=0.078];\fill[black!3] (1.135,1.857) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (1.160,1.827) circle[radius=0.078];
\begin{scope}\clip (-1.301,1.679) circle[radius=0.078];\fill[black!24] (-1.301,1.679) circle[radius=0.078];\fill[black!3] (-1.326,1.708) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (-1.301,1.679) circle[radius=0.078];
\begin{scope}\clip (-0.576,1.212) circle[radius=0.078];\fill[black!24] (-0.576,1.212) circle[radius=0.078];\fill[black!3] (-0.601,1.242) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (-0.576,1.212) circle[radius=0.078];
\begin{scope}\clip (0.945,1.304) circle[radius=0.078];\fill[black!24] (0.945,1.304) circle[radius=0.078];\fill[black!3] (0.920,1.333) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (0.945,1.304) circle[radius=0.078];
\begin{scope}\clip (1.877,0.723) circle[radius=0.078];\fill[black!24] (1.877,0.723) circle[radius=0.078];\fill[black!3] (1.852,0.752) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (1.877,0.723) circle[radius=0.078];
\begin{scope}\clip (2.105,-0.483) circle[radius=0.078];\fill[black!24] (2.105,-0.483) circle[radius=0.078];\fill[black!3] (2.080,-0.453) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (2.105,-0.483) circle[radius=0.078];
\begin{scope}\clip (1.301,-1.679) circle[radius=0.078];\fill[black!24] (1.301,-1.679) circle[radius=0.078];\fill[black!3] (1.276,-1.649) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (1.301,-1.679) circle[radius=0.078];
\begin{scope}\clip (-2.105,0.483) circle[radius=0.078];\fill[black!24] (-2.105,0.483) circle[radius=0.078];\fill[black!3] (-2.130,0.512) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (-2.105,0.483) circle[radius=0.078];
\begin{scope}\clip (-1.877,-0.723) circle[radius=0.078];\fill[black!24] (-1.877,-0.723) circle[radius=0.078];\fill[black!3] (-1.902,-0.694) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (-1.877,-0.723) circle[radius=0.078];
\begin{scope}\clip (-1.160,-1.827) circle[radius=0.078];\fill[black!24] (-1.160,-1.827) circle[radius=0.078];\fill[black!3] (-1.185,-1.798) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (-1.160,-1.827) circle[radius=0.078];
\begin{scope}\clip (-0.932,-0.272) circle[radius=0.078];\fill[black!24] (-0.932,-0.272) circle[radius=0.078];\fill[black!3] (-0.957,-0.243) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (-0.932,-0.272) circle[radius=0.078];
\begin{scope}\clip (0.369,-1.098) circle[radius=0.078];\fill[black!24] (0.369,-1.098) circle[radius=0.078];\fill[black!3] (0.344,-1.068) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (0.369,-1.098) circle[radius=0.078];
\begin{scope}\clip (0.228,-2.059) circle[radius=0.078];\fill[black!24] (0.228,-2.059) circle[radius=0.078];\fill[black!3] (0.203,-2.030) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (0.228,-2.059) circle[radius=0.078];
\begin{scope}\clip (1.529,-0.124) circle[radius=0.078];\fill[black!24] (1.529,-0.124) circle[radius=0.078];\fill[black!3] (1.504,-0.094) circle[radius=0.078];\end{scope}
\draw[black,line width=0.45pt] (1.529,-0.124) circle[radius=0.078];
\node[ct flab,fill=black!4,inner sep=1.2pt] at (-0.000,1.616) {$A$};
\node[ct flab,text=black!60] at (-1.423,-0.810) {$F_{5}$};
\node[ct flab] at (-1.358,0.476) {$F_{6}$};
\node[ct flab] at (1.107,-1.088) {$F_{9}$};
\node[ct flab] at (1.523,0.650) {$F_{10}$};
\node[ct pt] at (-0.939,1.446) {};
\node[ct lab,anchor=south] at (-0.999,1.806) {$X$};
\node[ct pt] at (-1.991,-0.120) {};
\node[ct lab,anchor=east] at (-2.051,-0.220) {$Y$};
\node[ct pt] at (1.817,-0.303) {};
\node[ct lab,anchor=west] at (2.147,-0.263) {$Z$};
\path[ct face] (4.474,0.406)--(5.537,-1.720)--(7.914,-1.720)--(8.726,-0.406)--(7.663,1.720)--(5.286,1.720)--cycle;
\path[ct near] (4.474,0.406)--(5.537,-1.720)--(7.914,-1.720)--(8.726,-0.406)--(7.663,1.720)--(5.286,1.720)--cycle;
\path[ct tri] (5.740,1.720)--(4.677,0.000)--(8.523,0.000)--cycle;
\path[draw=black,line width=0.5pt,line join=miter] (5.635,1.550)--(5.805,1.445)--(5.910,1.615);
\path[ct edge] (5.286,1.720)--(6.194,1.720);
\path[ct edge] (4.474,0.406)--(4.880,-0.406);
\path[ct edge] (8.726,-0.406)--(8.320,0.406);
\node[ct pt] at (5.740,1.720) {};
\node[ct lab,anchor=south] at (5.740,1.740) {$X$};
\node[ct pt] at (4.677,0.000) {};
\node[ct lab,anchor=east] at (4.607,0.020) {$Y$};
\node[ct pt] at (8.523,0.000) {};
\node[ct lab,anchor=west] at (8.593,0.020) {$Z$};
\node[ct flab,anchor=south west] at (6.080,1.740) {$A|F_{6}$};
\node[ct flab,anchor=north east] at (4.657,-0.300) {$F_{5}|F_{6}$};
\node[ct flab,anchor=south west] at (8.573,0.300) {$F_{9}|F_{10}$};
\end{tikzpicture}}\par
  \caption{At $Y$ and $Z$ a ring round a large hole meets one round a medium hole. At $X$, the midpoint of $A|F_6$, the long axis carried on meets the ring of $F_6$. From far above the midpoint of $F_7|F_8$ we see $XYZ$ square on, with $A$ edge on at the top.}\label{fig:contacts}
\par\endgroup
\clearpage

\setlength{\parskip}{0pt}

Take $YZ$ from the middle drawing below. With $XY$ from the left drawing as radius, swing an arc from $Y$, and with $XZ$ from the right drawing swing one from $Z$. They meet at $X$ above the line.

Look straight at $F_6$ and join its five edge midpoints. Now join the ten between successive faces on the zigzag. The half-turn that exchanges the small holes fixes the midpoint of $F_1|F_2$ and exchanges $A$ and $B$, so this midpoint lies halfway between them. Turning by fifths about their common axis gives alternate midpoints, whose opposites complete a regular decagon.

The step from $Y$ to the midpoint of $F_6|F_7$ is a side of both the pentagon on the left and the decagon in the middle. With the decagon's radius as unit, this side is $1/\varphi$, where $\varphi$ is the golden ratio, about $1.618$. The pentagon's diagonal $XY$ is $\varphi$ times as long, so $XY=1$.

\par\vspace{5pt}
{\centering\begin{tikzpicture}[pf,x=1pt,y=-1pt,
  dc fine/.style={draw=black!58,line width=.48pt},
  dc side/.style={draw=black,line width=.83pt},
  dc chord/.style={draw=black,line width=1.12pt},
  dc edge/.style={font=\scriptsize,inner sep=2pt},
  every node/.style={font=\footnotesize,inner sep=2pt}]
\def\dcR{41}
\pgfmathsetmacro{\dcr}{\dcR*sin(18)/sin(36)}
\pgfmathsetmacro{\dcface}{\dcr/cos(36)}
\newcommand{\dcTen}[1]{%
  \draw[dc fine] (#1:\dcR) \foreach \i in {1,...,9}{--({#1-36*\i}:\dcR)} --cycle;
  \foreach \i in {0,...,9}
    \fill[black!62] ({#1-36*\i}:\dcR) circle[radius=1.05pt];}
\begin{scope}[shift={(0,{\dcR*sin(18)})}]
  \path[dc fine,fill=black!4] (144:\dcface) \foreach \i in {1,...,4}{--({144-72*\i}:\dcface)} --cycle;
  \draw[dc fine] (180:\dcr) \foreach \i in {1,...,4}{--({180-72*\i}:\dcr)} --cycle;
  \draw[dc side,line width=1.55pt] (180:\dcr)--node[left=10pt] {$1/\varphi$} (108:\dcr);
  \draw[dc chord] (180:\dcr)--node[above,xshift=-1.3pt] {$1$} (-36:\dcr);
  \foreach \i in {0,...,4}\fill ({180-72*\i}:\dcr) circle[radius=1.42pt];
  \node[left=2pt] at (180:\dcr) {$Y$};
  \node[right=2.5pt] at (-36:\dcr) {$X$};
  \node[dc edge,above=2.7pt,xshift=-2pt] at (-108:\dcr) {$F_4|F_6$};
  \node[dc edge,below left=0pt] at (108:\dcr) {$F_6|F_7$};
  \node at (1,5) {$F_6$};
\end{scope}
\begin{scope}[xshift=122pt]
  \fill[black!10] (162:\dcR)--(126:\dcR)--(90:\dcR)--(54:\dcR)--(18:\dcR)--cycle;
  \dcTen{162}
  \node[dc edge] at (-18,-10) {above $A$};
  \draw[dc side] (162:\dcR)--node[left=5pt] {$1/\varphi$} (126:\dcR)--(90:\dcR)--(54:\dcR)--(18:\dcR);
  \draw[dc side,line width=1.55pt] (162:\dcR)--(126:\dcR);
  \draw[dc chord] (162:\dcR)--node[above] {$2\sin72^\circ$} (18:\dcR);
  \draw[dc side] (0,0)--node[right] {$1$} (270:\dcR);
  \fill (0,0) circle[radius=1.05pt];
  \foreach \i in {0,...,4}\fill ({162-36*\i}:\dcR) circle[radius=1.42pt];
  \node[left] at (162:\dcR) {$Y$};
  \node[right] at (18:\dcR) {$Z$};
  \node[dc edge,below left] at (126:\dcR) {$F_6|F_7$};
  \node[dc edge,below] at (90:\dcR) {$F_7|F_8$};
  \node[dc edge,below right] at (54:\dcR) {$F_8|F_9$};
\end{scope}
\begin{scope}[xshift=256pt]
  \fill[black!10] (144:\dcR)--(108:\dcR)--(72:\dcR)--(36:\dcR)--cycle;
  \dcTen{144}
  \node[dc edge] at (-17,-10) {above $F_2$};
  \draw[dc side] (144:\dcR)--(108:\dcR)--(72:\dcR)--(36:\dcR);
  \draw[dc side] (0,0)--node[right=1pt] {$1$} (-72:\dcR);
  \fill (0,0) circle[radius=1.05pt];
  \draw[dc chord] (144:\dcR)--node[above] {$\varphi$} (36:\dcR);
  \foreach \i in {0,...,3}\fill ({144-36*\i}:\dcR) circle[radius=1.42pt];
  \node[left] at (144:\dcR) {$X$};
  \node[right] at (36:\dcR) {$Z$};
  \node[dc edge,below left] at (108:\dcR) {$A|F_8$};
  \node[dc edge,below right] at (72:\dcR) {$F_8|F_{10}$};
\end{scope}
\end{tikzpicture}\par}
\vspace{3pt}

Halfway between any two opposite faces lies such a decagon of radius~1. Between $F_2$ and $F_7$ three steps give $XZ=2\cos36^\circ=\varphi$. Between $A$ and $B$ four give $YZ=2\sin72^\circ$, whose square is $2+\varphi=1+\varphi^2=XY^2+XZ^2$. So the angle at $X$ is right.

Euclid builds a dodecahedron on a cube by putting a roof on each face. Each ridge is a dodecahedron edge raised by half its length (\emph{Elements}, Book~XIII, Proposition~17~\cite{heath}). Cut across $A|F_6$ at $X$ (Figure~\ref{fig:oval}). The shaded triangle has half a cube edge for base and half a dodecahedron edge for height. A cube edge is a pentagon diagonal, so the triangle has the shape of $XYZ$, with its right angle at the foot of the height.

Suppose that from far above the cube face the ellipse on $A$ looks round and as broad along the ridge as the large hole on $F_6$ (Figure~\ref{fig:views}, left). Along the ridge we see the short half-axis $b=6$ in full. Down the slope the long half-axis $a$ projects to the same length, since we see a circle. Scaled to base $b$, the triangle has hypotenuse $a$. Call its height $f$.

A regular decagon on the rim of the large hole has radius $b$, with chords $f$ for one step and $a$ for two (Euclid, Book~XIII, Propositions~9 and~10~\cite{heath}). On the outer ring two steps join the midpoints of adjacent edges, so the chord is half the diagonal across that corner. The hole is 12 across and the ring 16, so $2a$ is three quarters of the diagonal, about~14.1.

The excavators give 21.5 millimeters for both short axes and the large hole marked 2, and 25.5 and 26 for the long axes~\cite[Fig.~12]{guillier}. Taking the edge as 21 millimeters again, our construction gives 25.5 for the long axis.

\par\vspace{6pt}
\begingroup\centering\captionsetup{type=figure,margin=0pt,skip=5pt}
  \scalebox{1.065}{\begin{tikzpicture}[x=1pt,y=1pt,scale=1.015,line cap=round,line join=round,
  fine/.style={line width=.48pt,draw=black!62},
  rim/.style={draw=black,line width=.83pt},
  boldline/.style={draw=black,line width=1.09pt},
  every node/.style={font=\small,inner sep=1.3pt}]
\pgfmathsetmacro{\gold}{(1+sqrt(5))/2}
\pgfmathsetmacro{\rB}{39}
\pgfmathsetmacro{\rF}{\rB/\gold}
\pgfmathsetmacro{\rA}{2*\rB*sin(36)}
\newcommand{\proftri}[1]{%
  \pgfmathsetmacro{\rise}{#1/\gold}
  \fill[black!13] (-#1,0)--(0,0)--(0,\rise)--cycle;
  \draw[boldline] (-#1,0)--(0,0)--(0,\rise)--cycle;
  \draw[line width=.54pt] (-4,0)--(-4,4)--(0,4);
  \foreach \u/\v in {-#1/0,0/0,0/\rise}
    \fill (\u,\v) circle[radius=1.17pt];}
\begin{scope}[shift={(0,-15)}]
  \proftri{51}
  \node[below=.8pt] at (-51,0) {$Z$};
  \node[below=.8pt] at (0,0) {$X$};
  \node[above=.8pt] at (0,\rise) {$Y$};
\end{scope}
\begin{scope}[shift={(77,-15)}]
  \pgfmathsetmacro{\halfspan}{51}
  \pgfmathsetmacro{\rise}{\halfspan/\gold}
  \draw[fine] (0,0)--(\halfspan,0)--(0,\rise);
  \draw[fine] (-\halfspan,-12)--(-\halfspan,0) (\halfspan,-12)--(\halfspan,0);
  \proftri{\halfspan}
  \node[above=.8pt] at (0,\rise) {$A|F_6$};
  \node[above left=.4pt] at (-24,{27/\gold}) {$A$};
  \node[above right=.2pt] at (24,{27/\gold}) {$F_6$};
\end{scope}
\begin{scope}[shift={(194,0)}]
  \draw[rim] (0,0) ellipse [x radius=\rB pt,y radius=\rA pt];
  \draw[black!46,dash pattern=on 2pt off 2pt,line width=.42pt] (0,-\rA)--(0,\rA);
  \proftri{\rB}
  \fill (0,-\rF) circle[radius=1.17pt];
  \node[left=1pt] at (-\rB,0) {$T$};
  \node[below right=.6pt] at (0,0) {$C$};
  \node[right=.8pt] at (0,\rF) {$F$};
  \node[above left=.4pt] at ({-\rB/2},{\rF/2}) {$a$};
  \node[below=1pt] at ({-\rB/2},0) {$b$};
  \node[right=1pt] at (0,{\rF/2}) {$f$};
\end{scope}
\begin{scope}[shift={(296,0)}]
  \draw[fine] (0,0) circle[radius=\rB pt];
  \draw[black!48,line width=.45pt] (18:\rB)
    \foreach \q in {1,...,9} { -- ({18+36*\q}:\rB) } --cycle;
  \foreach \q in {0,...,9}
    \fill ({18+36*\q}:\rB) circle[radius=1.22pt];
  \draw[boldline] (126:\rB)--node[below=1.3pt]{$a$} (54:\rB);
  \draw[boldline] (270:\rB)--node[below=1.5pt,xshift=1pt]{$f$}(306:\rB);
  \draw[boldline] (0,0)--node[below=1pt]{$b$}(18:\rB);
  \fill (0,0) circle[radius=1.2pt];
\end{scope}
\end{tikzpicture}}\par
  \caption{The triangle $XYZ$, the ridge seen end on, the ellipse and the large hole. From the end $T$ of the short axis the distances to the foci are equal and add to $2a$. So $FT=a$ and $CF$, the distance to a focus from the center, is $f=b/\varphi$.}\label{fig:oval}
\par\endgroup
\clearpage

\par
\begingroup\centering\captionsetup{type=figure,margin=0pt,skip=7pt}
  \scalebox{1.038}{\begin{tikzpicture}[pf,x=1pt,y=1pt,
  cu wire/.style={black!58,line width=.56pt,dash pattern=on 2.6pt off 1.8pt},
  cu back/.style={black!32,line width=.45pt},
  cu edge/.style={black!78,line width=.66pt},
  cu ridge/.style={black,line width=1.85pt},
  cu back ridge/.style={black!45,line width=1.45pt}]

\begin{scope}[xshift=0pt]
\fill[black!7] (-66.020,41.972)--(-7.708,65.846)--(66.020,46.964)--(7.708,23.090)--cycle;
\fill[black!9] (-66.020,41.972)--(-22.783,77.785)--(22.783,66.115)--(7.708,23.090)--cycle;
\fill[black!17] (66.020,46.964)--(22.783,66.115)--(7.708,23.090)--cycle;
\draw[cu wire] (-66.020,-46.964)--(-7.708,-23.090);
\draw[cu edge] (-66.020,-46.964)--(-66.020,41.972);
\draw[cu edge] (-66.020,-46.964)--(7.708,-65.846);
\draw[cu wire] (-7.708,-23.090)--(-7.708,65.846);
\draw[cu wire] (-7.708,-23.090)--(66.020,-41.972);
\draw[cu edge] (-66.020,41.972)--(-7.708,65.846);
\draw[cu edge] (-66.020,41.972)--(7.708,23.090);
\draw[cu edge] (-7.708,65.846)--(66.020,46.964);
\draw[cu edge] (66.020,-41.972)--(7.708,-65.846);
\draw[cu edge] (66.020,-41.972)--(66.020,46.964);
\draw[cu edge] (7.708,-65.846)--(7.708,23.090);
\draw[cu edge] (66.020,46.964)--(7.708,23.090);
\draw[cu edge] (-66.020,41.972)--(-22.783,77.785);
\draw[cu back] (-22.783,77.785)--(-7.708,65.846);
\draw[cu edge] (66.020,46.964)--(22.783,66.115);
\draw[cu edge] (22.783,66.115)--(7.708,23.090);
\draw[cu ridge] (-22.783,77.785)--(22.783,66.115);
\draw[black,line width=.65pt,fill=white] (-66.020,-46.964) circle[radius=2.35pt];
\draw[black!40,line width=.65pt,fill=white] (-7.708,-23.090) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (-66.020,41.972) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (-7.708,65.846) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (66.020,-41.972) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (7.708,-65.846) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (66.020,46.964) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (7.708,23.090) circle[radius=2.35pt];
\fill (-22.783,77.785) circle[radius=1.65pt];
\fill (22.783,66.115) circle[radius=1.65pt];
\node[above,font=\footnotesize,inner sep=5pt] at (0,71.950) {$A|F_4$};
\node[above left,font=\footnotesize,inner sep=2.6pt] at (-22.783,77.785) {$19$};
\node[above right,font=\footnotesize,inner sep=2.6pt] at (22.783,66.115) {$20$};
\node[left,font=\footnotesize,inner sep=5.2pt] at (-66.020,41.972) {$6$};
\node[right,font=\footnotesize,inner sep=5.2pt] at (66.020,46.964) {$13$};
\node[below right,font=\footnotesize,inner sep=3.6pt] at (7.708,23.090) {$1$};
\node[below left,yshift=-5pt,font=\footnotesize,inner sep=3.6pt] at (-7.708,65.846) {$18$};
\end{scope}
\begin{scope}[xshift=211pt]
\fill[black!9] (-66.020,41.972)--(-22.783,77.785)--(22.783,66.115)--(7.708,23.090)--cycle;
\fill[black!17] (66.020,46.964)--(22.783,66.115)--(7.708,23.090)--cycle;
\draw[cu back] (-22.783,-66.115)--(-7.708,-23.090);
\draw[cu back] (-7.708,-23.090)--(-41.627,22.654);
\draw[cu back] (-7.708,-23.090)--(47.175,-8.168);
\draw[cu back ridge] (-41.627,22.654)--(-77.666,7.899);
\draw[cu back] (-41.627,22.654)--(-7.708,65.846);
\draw[cu back] (-22.783,77.785)--(-7.708,65.846);
\draw[cu back] (-7.708,65.846)--(47.175,46.797);
\draw[cu back ridge] (47.175,46.797)--(47.175,-8.168);
\draw[cu back] (47.175,46.797)--(66.020,46.964);
\draw[cu back] (47.175,-8.168)--(66.020,-41.972);
\draw[cu wire,black!31] (-66.020,-46.964)--(-7.708,-23.090);
\draw[cu wire] (-66.020,-46.964)--(-66.020,41.972);
\draw[cu wire] (-66.020,-46.964)--(7.708,-65.846);
\draw[cu wire,black!31] (-7.708,-23.090)--(-7.708,65.846);
\draw[cu wire,black!31] (-7.708,-23.090)--(66.020,-41.972);
\draw[cu wire] (-66.020,41.972)--(-7.708,65.846);
\draw[cu wire] (-66.020,41.972)--(7.708,23.090);
\draw[cu wire] (-7.708,65.846)--(66.020,46.964);
\draw[cu wire] (66.020,-41.972)--(7.708,-65.846);
\draw[cu wire] (66.020,-41.972)--(66.020,46.964);
\draw[cu wire] (7.708,-65.846)--(7.708,23.090);
\draw[cu wire] (66.020,46.964)--(7.708,23.090);
\draw[cu edge] (-47.175,8.168)--(-66.020,41.972);
\draw[cu edge] (-47.175,8.168)--(7.708,23.090);
\draw[cu edge] (-47.175,-46.797)--(-66.020,-46.964);
\draw[cu edge] (-47.175,-46.797)--(7.708,-65.846);
\draw[cu edge] (-66.020,-46.964)--(-22.783,-66.115);
\draw[cu edge] (-66.020,-46.964)--(-77.666,7.899);
\draw[cu back ridge] (-22.783,-66.115)--(22.783,-77.785);
\draw[cu edge] (-77.666,7.899)--(-66.020,41.972);
\draw[cu edge] (-66.020,41.972)--(-22.783,77.785);
\draw[cu edge] (66.020,-41.972)--(22.783,-77.785);
\draw[cu edge] (66.020,-41.972)--(77.666,-7.899);
\draw[cu edge] (22.783,-77.785)--(7.708,-65.846);
\draw[cu edge] (7.708,-65.846)--(41.627,-22.654);
\draw[cu edge] (41.627,-22.654)--(7.708,23.090);
\draw[cu edge] (77.666,-7.899)--(66.020,46.964);
\draw[cu edge] (66.020,46.964)--(22.783,66.115);
\draw[cu edge] (22.783,66.115)--(7.708,23.090);
\draw[cu ridge] (-22.783,77.785)--(22.783,66.115);
\draw[cu ridge] (-47.175,8.168)--(-47.175,-46.797);
\draw[cu ridge] (41.627,-22.654)--(77.666,-7.899);
\draw[black,line width=.65pt,fill=white] (-66.020,-46.964) circle[radius=2.35pt];
\draw[black!40,line width=.65pt,fill=white] (-7.708,-23.090) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (-66.020,41.972) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (-7.708,65.846) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (66.020,-41.972) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (7.708,-65.846) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (66.020,46.964) circle[radius=2.35pt];
\draw[black,line width=.65pt,fill=white] (7.708,23.090) circle[radius=2.35pt];
\fill (-22.783,77.785) circle[radius=1.65pt];
\fill (22.783,66.115) circle[radius=1.65pt];
\fill (-47.175,8.168) circle[radius=1.65pt];
\fill (-47.175,-46.797) circle[radius=1.65pt];
\fill (41.627,-22.654) circle[radius=1.65pt];
\fill (77.666,-7.899) circle[radius=1.65pt];
\node[above,font=\footnotesize,inner sep=5pt] at (0,71.950) {$A|F_4$};
\node[above left,font=\footnotesize,inner sep=2.6pt] at (-22.783,77.785) {$19$};
\node[above right,font=\footnotesize,inner sep=2.6pt] at (22.783,66.115) {$20$};
\node[font=\footnotesize,inner sep=1pt] at (-34,44) {$A$};
\node[left,font=\footnotesize,inner sep=4pt] at (-47.175,8.168) {$5$};
\node[above right,xshift=4pt,font=\footnotesize,inner sep=2.6pt] at (-47.175,-46.797) {$4$};
\node[below right,font=\footnotesize,inner sep=2.6pt] at (41.627,-22.654) {$2$};
\node[right,font=\footnotesize,inner sep=4pt] at (77.666,-7.899) {$12$};
\draw[black!60,line width=.5pt] (-51,-19)--(-86,-19) node[left,black,font=\footnotesize] {$F_8|F_{10}$};
\draw[black!60,line width=.5pt] (60.5,-19)--(86,-19) node[right,black,font=\footnotesize] {$F_1|F_2$};
\end{scope}
\end{tikzpicture}}\par
  \caption{Euclid's cube after a fifth of a turn, with one ridge raised and then all six. The open circles mark its corners. The three ridges nearest us are in black, their opposites in gray.}\label{fig:cube}
\par\endgroup
\par\vspace{13pt}

Seen from above $A$, the long axis of its ellipse leads one way to $X$ on $A|F_6$ and the other past knob~1 along $F_2|F_{10}$, the first step of both walks. These two edges are ridges of the same cube. A third ridge runs between $F_3$ and $F_4$, and the other three are opposite these.

Five cubes have all eight corners at knobs~\cite[Week~155, p.~29]{BaezFindsIV}. Looking down on $A$, turn just our cube clockwise by a fifth of a turn about the axis through $A$ and $B$. The first two ridges move to $A|F_4$ and $F_8|F_{10}$.

The third ridge lies between the two small holes (Figure~\ref{fig:cube}). The ridge opposite it runs between the two large holes in $F_6$ and $F_7$. The four pinned views single out these ridges. Among the near faces only $F_1$ and $F_2$ share an edge, and among the far faces only $F_6$ and $F_7$. These are the two edges both walks leave out. Both take the other four ridges. We can find the cube in Figure~\ref{fig:knobs} too. The square under the ridge from 19 to 20 has corners 1, 6, 18 and 13, in order. The four opposite knobs form the other square.

The second walk takes the steps opposite those of the first. Any opposite pair missed by the first is therefore missed by both, and we found just one. Every walk is a rotation of this one or its mirror image, so each misses just one pair. The fifteen pairs are all alike, so of the thirty walks exactly two leave out each pair.

The two walks are mirror images of one another. A rotation that keeps the pair of edges must take each walk to itself, for a rotation keeps handedness. The three axes through the centers of the faces of the cube are the axes of the three half-turns that do so. Any two of them in succession give the third. With the identity they form the Klein four-group of rotations described by Khovanov and Robert~\cite[\S3.2]{khovanov}. The half-turn through the two edges we leave out carries either walker ten steps on. The other two reverse both walks, for each exchanges the ends of a step.

The \emph{Elements} closes soon after, with the proof that there are only five regular solids. In the \emph{Timaeus} Plato has both means, the arithmetic and the harmonic, go into the making of the soul of the world, and of sight he writes that ``the vision of day and night and of months and circling years has created the art of number''. He gives four of the five solids to the four elements, and for the one that remained, which is taken to be the dodecahedron, he says that ``God used it up for the Universe in his decoration thereof''~\cite{plato}.

And so our walk ends, as Hamilton would have it, where it began. Whatever the Gallo-Roman dodecahedra
were used for, they still have something to teach us.\par
\setlength{\parskip}{0pt}

\RemoveFromHook{para/begin}[roman-fit]
\clearpage
\section*{Appendix}
\begin{center}
  \captionsetup{type=figure}
  \includegraphics[width=\textwidth]{figures/fig-chart}
  \captionsetup{margin=0pt,justification=justified}
  \caption[The projections]{A chart of projections of our model, with knobs drawn as points and edges
  as lines. In the views through a face the kind of line shows where an edge lies: heavy for the edges of the
  near face, gray for those of the far face, thin for the edges leaving the near face, dotted for those leaving
  the far face and dashed for the zigzag between.\par\smallskip
  \emph{Top.} Four views from far away, with the ellipse on $A$ shaded and the one on $B$ in outline. Each view is turned on the page to keep $A$ above $B$ where both can be seen.
  Seen through the center of $A$ the dodecahedron has five-fold symmetry and the ellipse is at full length,
  and through the midpoint of the edge $A|F_6$ it has two-fold symmetry and the ellipse appears as a circle.
  Tilted from the center of $A$ as far toward the knob as that view is tilted toward the edge, the ellipse
  appears as a circle again, though the line of sight is no axis of symmetry, and through the knob of $A$,
  $F_2$ and $F_{10}$ the dodecahedron has three-fold symmetry and the ellipse is nearly round. Beside them is
  the view from the star point, the point above a face where the five edges leaving it would meet if carried
  on, which is a tip of the small stellated dodecahedron, so that those edges are seen end-on.\par\smallskip
  \emph{Bottom.}
  The view through each pair of opposite holes, from both ends, with the near hole shaded and the rim of the far hole drawn in outline. Looking through a smaller hole at a larger one, we see the rims line up at one distance only.
  The four views on a gray ground, labeled pinned, are drawn at that distance. Above each we give the distance
  from the eye to the near face, taking the distance between opposite faces as 1. The arrows point to the smaller holes.
  With the diameters exactly as $2:3:4$, the distance is 1 for small over large and 3 for medium over large.
  From the larger hole, or between equal holes, the rims never line up at any finite distance. The sign $\infty$ marks
  the two equal pairs. All eight views labeled free are drawn from distance~2.}\label{fig:chart}
\end{center}
\clearpage
\Needspace{9\baselineskip}

\Needspace{18\baselineskip}
\section*{Changelog}
\addcontentsline{toc}{section}{Changelog}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt plus 1pt minus .5pt}
\clubpenalty=10000\widowpenalty=10000
\newcommand{\PFcurrent}{\noindent\textbf{This revision.}\enspace\ignorespaces}
\newcommand{\PFversion}[2]{\par\Needspace{3\baselineskip}\addvspace{2pt}\noindent\textbf{Version~#1 (#2).}\enspace\ignorespaces}
\PFversion{7}{26 December 2026} Page~2 compares the model with the excavators' drawing, made by the method of Duval and Tits, and cites one more photograph.

\PFversion{6}{26 December 2026} Page~2 states more briefly how the model places the holes. The drawing of the two rows of faces on page~5 is larger. Page~9 now turns the model about two opposite knobs and shows three views at a fixed distance, and it adds the diameter of the outer ring in millimeters. Minor edits to the prose.
\PFversion{5}{24 December 2026} Cited Guggenberger, who credits Allason-Jones and Miket with comparing the bronzes to Hamilton's game.
Page~2 explains how the photographs suggest the join in Figure~\ref{fig:net}. Page~5 gives the second walk in Figure~\ref{fig:knobs} by knob number. Walkers on different walks stay opposite from any pair of opposite starts.
The sighting rule on page~8 uses the model's exact ratio $2:3:4$.
On page~11 matching two walks may require a rotation after reflection.

\PFversion{4}{22 December 2026} We update a previous version to reflect better understanding after studying the perspective of the museum photographs. In the model of Figure~\ref{fig:net} the rule that gave one walk now gives two, one of each hand.

\PFversion{3}{21 December 2026} Replaced the sighting diagram with three views through
$F_5$ (Figure~7 of version~3) and measured all three distances from the near face,
including in the appendix chart. Revised the passage on the engraved circles and
introduced the two rings in two steps.

\PFversion{2}{21 December 2026} Added illustrations of turns by fifths and compared
the sizes of the holes and the ellipse with the published measurements. Two rings
drawn round each circular hole give the same triangle $XYZ$ that version~1 obtained
by widening the holes. Added references and updated the attribution of the coin-blank
proposal on page~1.

\PFversion{1}{20 December 2026} First public version.
\par\endgroup
\end{document}